\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx,booktabs,array,microtype,enumitem,tikz}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\graphicspath{{./}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\DeclareMathOperator{\Ree}{Re}
\DeclareMathOperator{\Imm}{Im}
\DeclareMathOperator{\arcoth}{arcoth}
\DeclareMathOperator{\inter}{int}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle#1,#2\rangle}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\ii}{\mathrm i}
\setlist[enumerate]{leftmargin=2.2em,itemsep=2pt,topsep=3pt,label=\textup{(\alph*)}}
\title[Gauss--Seidel and successive over-relaxation]{Sharp worst-case rates for Gauss--Seidel and successive over-relaxation}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{27 December 2026}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Sharp worst-case rates for Gauss-Seidel and successive over-relaxation}}
\begin{document}
\begin{abstract}
For every $n\ge2$, every $\kappa>1$ and every relaxation parameter $0<\omega<2$ we determine the largest spectral radius of the SOR iteration matrix over all positive definite matrices with $n$ diagonal blocks and condition number at most $\kappa$. It is attained by $I+(\kappa-1)P_k$, where $P_k$ is the projection onto $k$ consecutive Fourier modes and $1\le k\le n-1$. For the Gauss--Seidel method, that is, for cyclic coordinate descent, the largest spectral radius $R_n(\kappa)$ satisfies
\[
 \lim_{n\to\infty}\lim_{\kappa\to\infty}n\kappa\,\bigl(1-R_n(\kappa)\bigr)=\frac{16\pi^2}{9},
\]
and for $n\ge3$ the eigenvalues of all Gauss--Seidel matrices with $n$ blocks fill the image of the open regular $n$-gon under $z\mapsto z^n$. If the diagonal blocks are normalised and only the smallest eigenvalue is prescribed, the equicorrelation matrices of Sun and Ye are extremal for every order of the blocks.

For the two questions of Sun and Ye on matrices with unequal diagonal entries we show that one sweep multiplies the energy of the error by at most $1-1/(n\kappa)$ whatever the diagonal is, and the largest possible condition-number ratio after Jacobi scaling of an $n\times n$ matrix is $n-2\sqrt n+O(1)$. Their conjecture on the triangular part of a positive semidefinite matrix is false, and we prove the sharp bound that replaces it. We also find the best relaxation parameters for the worst case, with sharp constants, and the asymptotic rate of cyclic projections onto $n\ge3$ subspaces in terms of their Friedrichs number.

The proofs average over cyclic shifts. This reduces each problem to the zeros of polynomials whose coefficients run through a polytope, and the edges of the polytope are convex directions for stability.
\end{abstract}
\maketitle
\tableofcontents
\clearpage
\begin{table}[!ht]
\centering\small
\renewcommand{\arraystretch}{1.42}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.335\textwidth}>{\raggedright\arraybackslash}p{0.47\textwidth}l@{}}
\toprule
Input & Conclusion & Statement\\
\midrule
$A>0$ with $n$ blocks, $\kappa(A)\le\kappa$, $0<\omega<2$ & $\max\rho(M_\omega(A))$ is attained by $I+(\kappa-1)P_k$ for some $1\le k<n$ & \hyperref[thm:main]{Theorem \ref*{thm:main}}\\
$n\ge3$, $\kappa(A)\le\kappa$ & nonzero eigenvalues of $M_\omega(A)$ lie in the image of $\{\kappa_n(z)\le\kappa\}$ under $z\mapsto z^n$ & \hyperref[thm:all]{Theorem \ref*{thm:all}}\\
$A_{ii}=1$, $\sigma\le A\le L$ & $\max\rho(M_\omega(A))$: eigenvalue $L$ on consecutive Fourier modes, one intermediate eigenvalue, $\sigma$ elsewhere & \hyperref[thm:unit]{Theorem \ref*{thm:unit}(a)}\\
$A_{ii}=1$, $A\ge\sigma$, any order of the blocks & $\max\rho(M_1(A))=\abs z^n$ for a largest root other than 1 of $z^n=\sigma z^{n-1}+1-\sigma$ & \hyperref[thm:unit]{Theorem \ref*{thm:unit}(b)}\\
$\kappa\to\infty$, then $n\to\infty$ & $n\kappa(1-R_n(\kappa))\to16\pi^2/9$ & \hyperref[thm:const]{Theorem \ref*{thm:const}(a)}\\
$\kappa$ fixed, $n\to\infty$ & $1-R_n(\kappa)\sim2\pi^2/((\kappa-1)^2\log^2n)$ & \hyperref[thm:const]{Theorem \ref*{thm:const}(b)}\\
leading minimax rates after relaxation & $1-\sigma\tan\frac\pi n$;\quad $1-\frac{\pi\sigma}{(L-\sigma)\log n}$;\quad $1-\frac{4\sqrt2\,\pi}{3\kappa\sqrt n}$ & \hyperref[thm:relax]{Theorem \ref*{thm:relax}}\\
$A>0$, any diagonal & $\norm{M_1(A)}_A^2\le1-\frac1{n\kappa(A)}$; answers Question 1 of \cite{SunYe} & \hyperref[thm:SY]{Theorem \ref*{thm:SY}(a)}\\
$\widehat A=D^{-1/2}AD^{-1/2}$ & $\sup\kappa(\widehat A)/\kappa(A)=n-2\sqrt n+O(1)$; answers Question 2 of \cite{SunYe} & \hyperref[thm:SY]{Theorem \ref*{thm:SY}(b)}\\
$A\ge0$, $A_{ii}=1$, triangular part $\Gamma(A)$ & $\norm{\Gamma(A)}\le\bigl(2+\frac1{2\pi}\log\frac n{\norm A}\bigr)\norm A$, with the best constant $\frac1{2\pi}$; disproves Conjecture 4.1 of \cite{SunYe} & \hyperref[thm:SY]{Theorem \ref*{thm:SY}(c)}\\
$n$ subspaces with Friedrichs number $c<1$ & best asymptotic rate of cyclic projections, for every $n$ and $c$ & \hyperref[thm:proj]{Theorem \ref*{thm:proj}}\\
\bottomrule
\end{tabular}
\caption{Main results.}\label{tab:results}
\end{table}

\section{Introduction}\label{sec:intro}

\subsection{The iteration}

Let $A=(A_{ij})_{1\le i,j\le n}$ be a positive definite matrix partitioned into $n\ge2$ blocks. We allow complex Hermitian matrices. Replacing complex scalars by their real two-dimensional multiplication matrices preserves the rates for real blocks. The blocks may have different sizes. They may also be operators between Hilbert spaces $H_1,\dots,H_n$, and positive definite then means $A\ge c$ for some $c>0$. Write
\[
 A=D+L+L^*,
\]
where $D$ is the block diagonal part and $L$ the strictly lower triangular part of $A$. One sweep of successive over-relaxation for $Ax=b$ with parameter $0<\omega<2$ multiplies the error by
\begin{equation}\label{eq:sor}
 M_\omega(A)=(D+\omega L)^{-1}\bigl((1-\omega)D-\omega L^*\bigr),\qquad M_1(A)=-(D+L)^{-1}L^*.
\end{equation}
The case $\omega=1$ is the Gauss--Seidel method. For the quadratic function $\frac12\ip x{Ax}-\ip bx$ it minimises over one block of variables after another, so it is cyclic coordinate descent. For $A=BB^*$ it is the method of Kaczmarz \cite{Kac} for the rows of $B$. For a twice continuously differentiable function with positive definite Hessian $A$ at a minimiser, $M_1(A)$ governs the convergence of cyclic minimisation near this point \cite{OR}.

All these iterations converge \cite{Ostrowski,Reich}. Their asymptotic factor per sweep is the spectral radius $\rho(M_\omega(A))$. How close to $1$ can it be when the condition number $\kappa(A)=\norm A\norm{A^{-1}}$ is given? Oswald \cite{Oswald} studied this question for the best $\omega$. Sun and Ye \cite{SunYe} studied it for $\omega=1$. For matrices with equal diagonal entries they proved that a sweep multiplies the energy of the error by at most $1-1/(n\kappa)$, and they gave equicorrelation matrices for which this factor is asymptotically not smaller than $(1-2\pi^2/(n\kappa))^2$. For unequal diagonal entries their bound in terms of $\kappa$ has $n^2\kappa$ in place of $n\kappa$. Yu and Diakonikolas \cite{YuDia} proved bounds for the method of Kaczmarz in terms of the correlations of the rows that are optimal up to constant factors. We determine the worst case.

\subsection{Prescribed condition number}

For $1\le k\le n$ let $P_k$ be the $n\times n$ matrix with the entries
\begin{equation}\label{eq:Pk}
 (P_k)_{ii}=\frac kn,\qquad (P_k)_{ij}=\frac{\sin(\pi k(i-j)/n)}{n\sin(\pi(i-j)/n)}\quad(i\ne j).
\end{equation}
It is the orthogonal projection of $\C^n$ onto the span of the $k$ orthogonal vectors $(e^{\pi\ii(2l-k-1)j/n})_{1\le j\le n}$, $1\le l\le k$. Their frequencies are consecutive, with spacing $2\pi/n$. The matrices $P_k$ are the discrete band-limiting projections of signal processing \cite{Slepian}.

\begin{theorem}\label{thm:main}
Let $n\ge2$, $\kappa>1$ and $0<\omega<2$. Among all positive definite matrices $A$ with $n$ blocks and $\kappa(A)\le\kappa$, the largest value of $\rho(M_\omega(A))$ is attained by one of the real symmetric Toeplitz matrices
\begin{equation}\label{eq:Ak}
 A_k=I+(\kappa-1)P_k,\qquad 1\le k\le n-1,
\end{equation}
with blocks of size one. With $\tau_k=(\kappa-1)/(n+k(\kappa-1))$ this value is
\begin{equation}\label{eq:Rn}
 R_n(\kappa,\omega)=\max_{1\le k\le n-1}\max\Bigl\{\abs z^n:\ \tfrac{(-1)^{k-1}}\omega z^n+\tau_k\sum_{m=1}^{n-1}\frac{\sin(\pi km/n)}{\sin(\pi m/n)}\,z^m+1-\tfrac1\omega=0\Bigr\}.
\end{equation}
In the energy norm $\norm x_A=\ip x{Ax}^{1/2}$ and over the same matrices,
\begin{equation}\label{eq:uniform}
 \lim_{m\to\infty}\Bigl(\sup_A\norm{M_\omega(A)^m}_A\Bigr)^{1/m}=R_n(\kappa,\omega).
\end{equation}
\end{theorem}

By \eqref{eq:uniform}, $R_n(\kappa,\omega)$ is also the factor per sweep in the best bound for the error that holds for all these matrices simultaneously. For the Gauss--Seidel method write $R_n(\kappa)=R_n(\kappa,1)$. For the method of Kaczmarz with $n$ linearly independent rows the best factor in terms of $\kappa(B)$ is $R_n(\kappa(B)^2)$. Then \eqref{eq:Rn} is an equation of degree $n-1$ after division by $z$, and
\begin{equation}\label{eq:R23}
 R_2(\kappa)=\Bigl(\frac{\kappa-1}{\kappa+1}\Bigr)^2,\qquad R_3(\kappa)=\frac8{\bigl(\sqrt{9+12/(\kappa-1)}-1\bigr)^3}.
\end{equation}
The matrix $A_1=1+\frac{\kappa-1}nJ$ with $J=(1)_{i,j}$ is the example of Sun and Ye. It is extremal for $n=2$. For $n=3$ the maximum is attained at $k=2$, and for every $n\ge3$ the matrix $A_1$ is not extremal when $\kappa$ is large (Section~\ref{sec:constants}).

The next theorem describes all eigenvalues. We use the convention $a/0=\infty$ for $a>0$. Let $g=2/\omega-1$, so that $0<g<\infty$, and for $\abs z<1$ put
\begin{equation}\label{eq:u}
 u_l(z)=\frac{1+e^{2\pi\ii l/n}z}{1-e^{2\pi\ii l/n}z}-g,\qquad N_j^\pm(z)=\sum_{l=0}^{n-1}\bigl(\Imm u_l(z)\overline{u_j(z)}\bigr)_\pm,
\end{equation}
where $t_\pm=\max(\pm t,0)$, and
\begin{equation}\label{eq:kappan}
 \kappa_n(z)=\max_{0\le j<n}\max\Bigl\{\frac{N_j^+(z)}{N_j^-(z)},\frac{N_j^-(z)}{N_j^+(z)}\Bigr\}\in[1,\infty],
\end{equation}
the maximum being over the $j$ with $u_j(z)\ne0$.

\begin{theorem}\label{thm:all}
Let $n\ge3$, $\kappa>1$ and $0<\abs z<1$. The number $z^n$ is an eigenvalue of $M_\omega(A)$ for some positive definite $A$ with $n$ blocks and $\kappa(A)\le\kappa$ if and only if $\kappa_n(z)\le\kappa$. For $\omega=1$, $\kappa_n(z)$ is finite if and only if $z$ lies in the interior of the regular $n$-gon $\cZ_n$ with vertices $e^{2\pi\ii l/n}$. Hence the eigenvalues of all Gauss--Seidel matrices $M_1(A)$ with $n$ blocks form the set
\begin{equation}\label{eq:allgs}
 \{z^n:\ z\in\inter\cZ_n\}.
\end{equation}
\end{theorem}

\begin{figure}[t]
\centering
\input{fig_eigenvalues}
\caption{The eigenvalues of all Gauss--Seidel matrices with $n=5$ blocks. Left, the function $\kappa_5$ of \eqref{eq:kappan} in the regular pentagon. Right, its image under $z\mapsto z^5$. A number $\lambda=z^5$ is an eigenvalue of $M_1(A)$ for some $A$ with $\kappa(A)\le\kappa$ if and only if $\kappa_5(z)\le\kappa$. The orange curves belong to $\kappa=20$; the dots inside are eigenvalues of $M_1(A)$ for $1100$ random matrices with $\kappa(A)\le20$. The largest modulus $R_5(20)=0.8811$ is attained at the marked corner, which belongs to $A_4=1+19P_4$.}\label{fig:eigenvalues}
\end{figure}

Figure~\ref{fig:eigenvalues} shows the level curves of $\kappa_5$. They consist of arcs that meet in corners, and the point of largest modulus is a corner. This is the content of Theorem~\ref{thm:main}, and Figure~\ref{fig:edges} explains it.

\subsection{Normalised diagonal}

The spectral radius of $M_\omega(A)$ does not change if $A$ is replaced by $EAE^*$ with an invertible block diagonal $E$. One may therefore normalise the diagonal blocks to $A_{ii}=1$ and prescribe bounds for the eigenvalues of the normalised matrix.

\begin{theorem}\label{thm:unit}
Let $0<\omega<2$ and $0<\sigma<1$, and consider positive definite matrices with $n$ blocks and $A_{ii}=1$ for all $i$.
\begin{enumerate}
\item Let $1<L\le n-(n-1)\sigma$, and write $n(1-\sigma)/(L-\sigma)=k+\varphi$ with an integer $k$ and $0\le\varphi<1$. The largest value of $\rho(M_\omega(A))$ subject to $\sigma\le A\le L$ is attained by the $n\times n$ circulant matrix whose eigenvalues are $L$ on $k$ consecutive Fourier modes, $\sigma+\varphi(L-\sigma)$ on the next mode and $\sigma$ on the others. If $\varphi=0$, it is also attained by the real matrix $\sigma+(1-\sigma)\frac nkP_k$.
\item The largest value of $\rho(M_\omega(A))$ subject to $A\ge\sigma$ is attained by the equicorrelation matrix $\sigma+(1-\sigma)J$. It does not change if the order of the blocks may be chosen for each matrix. For $\omega=1$ it is $\abs z^n$, where $z$ is the root of largest modulus, other than $z=1$, of
\begin{equation}\label{eq:equi}
 z^n=\sigma z^{n-1}+1-\sigma.
\end{equation}
\end{enumerate}
\end{theorem}

For example, the maximum in (b) for $\omega=1$ is $(1-\sigma)^2$ for $n=2$ and $(1-\sigma)^{3/2}$ for $n=3$. Part (b) says that the equicorrelation matrix is the worst case for every rule that selects the order of the blocks. Random orders that are renewed in every sweep behave differently. Lee and Wright \cite{LeeWright} showed that they are much faster for this matrix, and Li and Sun \cite{LiSun} proved that $\frac1\sigma\log\frac1\varepsilon$ sweeps suffice for every $A\ge\sigma$ with $\sigma\le\frac12$, in expectation. Kim, Lee and Yun \cite{KLY} conjectured that equicorrelation matrices are the worst case for random orders too, up to signs and uncoupled coordinates.

\subsection{Sharp constants}

Put $S_k=\sum_{j=1}^k\cot(\pi j/n)$ for $1\le k\le n-1$.

\begin{theorem}\label{thm:const}
\begin{enumerate}
\item For fixed $n\ge2$ and $\kappa\to\infty$,
\begin{equation}\label{eq:an}
 R_n(\kappa)=1-\frac{2a_n}\kappa+O(\kappa^{-2}),\qquad a_n=\min_{1\le k\le n-1}\frac{nk}{k^2+S_k^2},\qquad \lim_{n\to\infty}na_n=\frac{8\pi^2}9.
\end{equation}
For all large $n$ the minimum is attained at $k=2$ only.
\item For fixed $\kappa>1$ and $n\to\infty$, \quad$\displaystyle 1-R_n(\kappa)=\frac{2\pi^2+o(1)}{(\kappa-1)^2\log^2n}$.
\item The maximum in Theorem~\textup{\ref{thm:unit}(b)} for $\omega=1$ is $1-2\sigma\sin^2\frac\pi n+O(\sigma^2)$ for fixed $n$ and $\sigma\to0$, and $\displaystyle1-\frac{2\pi^2\sigma+o(1)}{(1-\sigma)^2n^2}$ for fixed $\sigma$ and $n\to\infty$.
\item The maximum in Theorem~\textup{\ref{thm:unit}(a)} for $\omega=1$ is $\displaystyle1-\frac{2\pi^2\sigma+o(1)}{(L-\sigma)^2\log^2n}$ for fixed $\sigma<1<L$ and $n\to\infty$.
\end{enumerate}
\end{theorem}

By (a), in the successive limits $\varepsilon\downarrow0$, $\kappa\to\infty$ and $n\to\infty$, reducing the error by a factor $\varepsilon$ takes in the worst case
\[
 \frac{9+o(1)}{16\pi^2}\,n\kappa\,\log\frac1\varepsilon
\]
sweeps, and $9/(16\pi^2)=0.0570$. The extremal matrix has two large eigenvalues. It is the matrix
\[
 A_2=1+(\kappa-1)P_2,\qquad (P_2)_{ij}=\frac2n\cos\frac{\pi(i-j)}n,
\]
and $\frac n2P_2$ is the Gram matrix of the $n$ unit vectors in the plane with the angles $\pi j/n$, $1\le j\le n$. For the matrix $A_1$ of Sun and Ye the constant is $1/(2\pi^2)=0.0507$. Figure~\ref{fig:constants} shows $n\kappa(1-R_n(\kappa))$ and the number $k$ of large eigenvalues of the extremal matrix.

Part (c) compares cyclic with random selection. If $A_{ii}=1$ and $A\ge\sigma$, minimising over a block chosen uniformly at random multiplies the expected energy of the error by at most $1-\sigma/n$ \cite{LevLew,Nesterov}, hence by about $1-\sigma$ in $n$ steps. For the cyclic method the worst asymptotic energy factor per sweep is $1-4\sigma\sin^2(\pi/n)+O(\sigma^2)$. For small $\sigma$ it therefore needs up to $1/(4\sin^2(\pi/n))\sim n^2/(4\pi^2)$ times as many steps, in this comparison with the independent-sampling guarantee.

\begin{figure}[t]
\centering
\input{fig_constants}
\caption{Left, $n\kappa(1-R_n(\kappa))$ as a function of $n$, with the limit $16\pi^2/9=17.55$ of Theorem~\ref{thm:const}(a). The orange curve is the limit $\kappa\to\infty$ of the same quantity for the matrix $A_1$ of Sun and Ye. For fixed $\kappa$ the curves turn upwards, in accordance with Theorem~\ref{thm:const}(b). Right, the number $k$ of large eigenvalues of the extremal matrix $A_k$.}\label{fig:constants}
\end{figure}

\subsection{The relaxation parameter}

\begin{theorem}\label{thm:relax}
\begin{enumerate}
\item Let $n\ge3$ be fixed. Over all $A\ge\sigma$ with $A_{ii}=1$,
\[
 \min_\omega\max_A\rho(M_\omega(A))=1-\sigma\tan\frac\pi n+O(\sigma^2)\qquad(\sigma\to0),
\]
and $\omega=2/(1+\cot\frac\pi n)$ attains this expansion.
\item Let $\sigma<1<L$ be fixed. Over all $\sigma\le A\le L$ with $A_{ii}=1$, both $\min_\omega\max_A\rho(M_\omega(A))$ and $\sup_A\min_\omega\rho(M_\omega(A))$ are
\[
 1-\frac{\pi\sigma+o(1)}{(L-\sigma)\log n}\qquad(n\to\infty).
\]
\item Let $n\ge3$ be fixed. Then $\min_\omega R_n(\kappa,\omega)=1-2b_n/\kappa+O(\kappa^{-2})$ as $\kappa\to\infty$, where
\[
 b_n=\max_{g>0}\min_{1\le k\le n-1}\frac{nkg}{k^2g^2+S_k^2},\qquad \lim_{n\to\infty}\sqrt n\,b_n=\frac{2\sqrt2\,\pi}3.
\]
\end{enumerate}
\end{theorem}

By (a), over-relaxation is best for $n=3$, the Gauss--Seidel method itself for $n=4$, and under-relaxation for $n\ge5$, where the number of sweeps falls from order $n^2/\sigma$ to order $n/\sigma$. In (b), the second quantity is the one studied by Oswald. With $L=\kappa\sigma$ it is $1-(\pi+o(1))/((\kappa-1)\log n)$, so for a normalised diagonal (b) gives the constant in his bound $1-1/(\alpha_n\kappa)$, $\alpha_n\approx\log n$. By (c), in the indicated order of limits a parameter that depends on $n$ alone, namely $\omega\approx4\sqrt2\,\pi/(3\sqrt n)$, reduces the worst case from order $n\kappa$ to order $\sqrt n\,\kappa$ sweeps.

\begin{corollary}[The optimal leading relaxation parameter]\label{optimal}
For $n\ge3$ put
\[
 g_n=\max_{1\le k\le n-2}\frac{S_k}{\sqrt{k(n-1-k)}} .
\]
Then $b_n=n/((n-1)g_n)$. The unique maximizing $g$ in Theorem~\ref{thm:relax}(c) is $g_n$, so $\omega=2/(1+g_n)$ gives the optimal leading constant. For all sufficiently large $n$,
$g_n=S_2/\sqrt{2(n-3)}$.
\end{corollary}
\begin{proof}
Write $m=n-1$. The reciprocal objective multiplied by $n$ is
$\max_k(kg+S_k^2/(kg))$, including $mg$ since $S_m=0$. At $g_n$ this maximum is $mg_n$. Above $g_n$ the last term is larger. Since $S_k=S_{m-k}$, some maximizing index in the definition of $g_n$ satisfies $k\le m/2$. Its term has derivative $2k-m\le0$ at $g_n$ and is strictly convex, so at every smaller $g$ it is larger. For the last claim restrict to $k\le m/2$. The square of the expression defining $g_n$, divided by $n$, tends for fixed $k$ to $H_k^2/(\pi^2 k)$, where $H_k=\sum_{j=1}^k1/j$. For $k\to\infty$ it tends uniformly to zero by $S_k\le nH_k/\pi$. The unique maximum of $H_k^2/k$ occurs at two as shown in Section~\ref{sec:constants}.
\end{proof}
\subsection{Three problems of Sun and Ye}

Counting $O(n^2)$ arithmetic operations per dense scalar sweep, Sun and Ye \cite[Section 4.3]{SunYe} asked two questions. Can cyclic coordinate descent need more than order $n\kappa$ sweeps? Is the condition number of the scaled matrix $\widehat A=D^{-1/2}AD^{-1/2}$ bounded by a constant times $\kappa(A)$, or can the ratio be of order $n$? They also conjectured \cite[Conjecture 4.1]{SunYe} that there are constants $C_1$ and $C_2$ such that the triangular part $\Gamma(A)=D+L$ of a positive semidefinite $n\times n$ matrix with unit diagonal satisfies $\norm{\Gamma(A)}\le C_2\norm A$ whenever $\norm A\ge C_1\log^2n$.

\begin{theorem}\label{thm:SY}
\begin{enumerate}
\item For every positive definite matrix $A$ with $n$ blocks,
\begin{equation}\label{eq:onesweep}
 \norm{M_1(A)}_A^2\le1-\frac1{n\kappa(A)}.
\end{equation}
For fixed $n$ the supremum of $\norm{M_1(A)}_A^2$ over $\kappa(A)\le\kappa$ is $1-\dfrac{4+o(1)}{(n-1)\kappa}$ as $\kappa\to\infty$.
\item $\kappa(\widehat A)\le n\,\kappa(A)$, and for every $n\ge2$ the supremum of $\kappa(\widehat A)/\kappa(A)$ over all positive definite $n\times n$ matrices is at least $\dfrac{n^2}{4(n-1)}$. For scalar blocks this supremum is
\[
 n-2\sqrt n+O(1).
\]
\item For every positive semidefinite $n\times n$ matrix $A$ with unit diagonal,
\begin{equation}\label{eq:tri}
 \norm{\Gamma(A)}\le\Bigl(2+\frac1{2\pi}\log\frac n{\norm A}\Bigr)\norm A.
\end{equation}
For all even $k$ and all $b\ge1$ there is a real matrix $A$ of this kind with $n=kb$, $\norm A=2n/k$ and
\begin{equation}\label{eq:trilow}
 \norm{\Gamma(A)}\ge\Bigl(\frac1{2\pi}\log\frac{n}{\norm A}-\frac12\Bigr)\norm A.
\end{equation}
\end{enumerate}
\end{theorem}

Part (a) answers the first question: order $n\kappa$ sweeps suffice for every diagonal, and by Theorem~\ref{thm:main} the asymptotic factor is largest for matrices with constant diagonal. Part (b) shows that the ratio can be of order $n$. In (c), let $k$ be fixed and $b\to\infty$. Then $\norm A=2n/k$ exceeds every multiple of $\log^2n$, while $\norm{\Gamma(A)}/\norm A$ is at least $\frac1{2\pi}\log\frac k2-\frac12$, which is as large as we like. So the conjecture is false. For a normalised diagonal and $\tau=\norm A$, \eqref{eq:tri} gives
\begin{equation}\label{eq:interp}
 \norm{M_1(A)}_A^2\le1-\frac1{\kappa(A)\,\tau\,\bigl(2+\frac1{2\pi}\log\frac n\tau\bigr)^2},
\end{equation}
which is of the order $1-1/(n\kappa)$ for $\tau\approx n$ and $1-1/(\kappa\log^2n)$ for bounded $\tau$.

\subsection{Cyclic projections}

Let $V_1,\dots,V_n$ be closed subspaces of a Hilbert space with orthogonal projections $\Pi_1,\dots,\Pi_n$, and let $\Pi$ be the orthogonal projection onto $V=\bigcap V_i$. By Halperin's theorem \cite{Halperin}, $(\Pi_n\cdots\Pi_1)^m\to\Pi$ strongly. If all $V_i=V$ the error vanishes after the first projection. Otherwise the rate is governed by the Friedrichs number $c\in[0,1]$ of Badea, Grivaux and M\"uller \cite{BGM}, which can be defined by
\begin{equation}\label{eq:friedrichs}
 1+(n-1)c=\norm{\Pi_1+\dots+\Pi_n-n\Pi}
\end{equation}
if not all $V_i$ are equal to $V$. For $n=2$ it is the cosine of the Friedrichs angle, and $\norm{(\Pi_2\Pi_1)^m-\Pi}=c^{2m-1}$ by Kayalar and Weinert \cite{KW}. For $n\ge3$ the known bound is $\norm{(\Pi_n\cdots\Pi_1)^m-\Pi}\le\bigl(1-(\frac{1-c}{4n})^2\bigr)^{m/2}$ \cite[Theorem 4.4]{BGM}.

Feshchenko~\cite{Fesh} studies the norm after the first sweep. We determine the spectral radius, which controls many sweeps.
\begin{theorem}\label{thm:proj}
Let $n\ge2$ and $t=1+(n-1)c$, write $n=kt+s$ with an integer $k$ and $0\le s<t$, and put
\begin{equation}\label{eq:rnc}
 r_n(c)=\frac1n\Bigl|t\sum_{l=0}^{k-1}e^{2\pi\ii l/n}+s\,e^{2\pi\ii k/n}\Bigr|.
\end{equation}
Then
\begin{equation}\label{eq:proj}
 \rho(\Pi_n\cdots\Pi_1-\Pi)\le r_n(c)^n,\qquad \norm{(\Pi_n\cdots\Pi_1)^m-\Pi}\le e(m+1)\,r_n(c)^{n(m-1)}\quad(m\ge1).
\end{equation}
For all $n\ge2$ and $0\le c<1$ there are lines $V_1,\dots,V_n$ in $\C^{k+1}$ with Friedrichs number $c$ for which $\rho(\Pi_n\cdots\Pi_1-\Pi)=r_n(c)^n$. If $c\ge\frac{n-2}{2(n-1)}$, then
\begin{equation}\label{eq:rnclarge}
 r_n(c)^2=1-4\beta(1-\beta)\sin^2\frac\pi n,\qquad \beta=\frac{(n-1)(1-c)}n.
\end{equation}
\end{theorem}

So $r_n(c)^n$ is the best factor per sweep in terms of $n$ and $c$. It is $c^2$ for $n=2$. For three subspaces it is $\bigl((1-2c+4c^2)/3\bigr)^{3/2}$ if $c\ge\frac14$ and $(2c)^3$ if $c\le\frac14$. As $c\to1$ it is $1-2(n-1)(1-c)\sin^2\frac\pi n+O((1-c)^2)$.

\subsection{Outline of the proofs}

Let $M_\omega(A)x=z^nx$ and write $x_j=z^jy_j$. In terms of $y$ the eigenvalue equation is invariant under cyclic shifts of the indices. Averaging over the shifts leaves only the numbers $q_l=\ip{y^{(l)}}{Ay^{(l)}}/\norm y^2$, where $y^{(l)}_j=e^{-2\pi\ii lj/n}y_j$, and they lie between the smallest and the largest eigenvalue of $A$. Hence every eigenvalue of $M_\omega(A)$ is an eigenvalue of $M_\omega(C)$ for a circulant matrix $C$ with eigenvalues $q_0,\dots,q_{n-1}$ (Section~\ref{sec:average}).

For circulant matrices the numbers $z$ are the zeros of a polynomial $F_q$ that is linear in $q$, and $q$ runs through a polytope. If $q$ moves along an edge and all zeros lie in a disc $\abs z<r$ at both ends, then they do so in between. This property is called a convex direction in robust control \cite{Rantzer}. It holds here because the difference of two polynomials on the edge has all its zeros on the unit circle, except for one at the origin (Section~\ref{sec:convex}). So the maximum is attained at a vertex. At the maximum, $0$ is a boundary point of a convex polygon spanned by points on a circle, and a supporting line separates the large eigenvalues from the small ones. This puts the large eigenvalues at consecutive modes (Section~\ref{sec:proofs}). The remaining sections contain the asymptotic analysis, the results on the problems of Sun and Ye, and cyclic projections, where the same averaging leads to a linear programme.

\section{Averaging over cyclic shifts}\label{sec:average}

Throughout, $\theta_l=2\pi l/n$, and indices of blocks and modes are read modulo $n$. For $q=(q_0,\dots,q_{n-1})\in(0,\infty)^n$ put
\begin{equation}\label{eq:F}
 c_m=\frac1n\sum_{l=0}^{n-1}q_le^{\ii\theta_lm},\qquad F_q(z)=\frac{c_0}\omega z^n+\sum_{m=1}^{n-1}c_mz^m+\Bigl(1-\frac1\omega\Bigr)c_0,
\end{equation}
and let $C_q=(c_{j-i})_{1\le i,j\le n}$, the Hermitian circulant matrix with eigenvalues $q_0,\dots,q_{n-1}$. Since $\sum_{m=0}^{n-1}(e^{\ii\theta_l}z)^m=(1-z^n)/(1-e^{\ii\theta_l}z)$ and $\frac1\omega=\frac{1+g}2$,
\begin{equation}\label{eq:Fu}
 F_q(z)=\sum_{m=0}^{n-1}c_mz^m-\frac{c_0}\omega(1-z^n)=\frac{1-z^n}{2n}\sum_{l=0}^{n-1}q_lu_l(z)\qquad(z^n\ne1).
\end{equation}

\begin{lemma}\label{lem:circ}
Let $q\in(0,\infty)^n$. All zeros of $F_q$ lie in the disc $\abs z<1$. If $F_q(z)=0$, then $z^n$ is an eigenvalue of $M_\omega(C_q)$.
\end{lemma}

\begin{proof}
If $z=e^{-\ii\theta_l}$, then $F_q(z)=\sum_mc_me^{-\ii\theta_lm}=q_l>0$. If $\abs z\ge1$ and $z^n\ne1$, then
\[
 \Ree\frac{1+v}{1-v}=\frac{1-\abs v^2}{\abs{1-v}^2}\le0\quad(\abs v=\abs z),\qquad\text{so}\qquad \Ree\sum_lq_lu_l(z)\le-g\sum_lq_l<0,
\]
and $F_q(z)\ne0$ by \eqref{eq:Fu}. The second statement is \eqref{eq:shift} below for $A=C_q$ and $y=(1,\dots,1)$. For $z=0$, which is a zero only if $\omega=1$, it holds because the first column of $M_1(A)$ vanishes.
\end{proof}

\begin{proposition}\label{prop:average}
Let $A$ be positive definite with $n$ blocks, and let $z^n\ne0$ be an eigenvalue of $M_\omega(A)$, or a point of its approximate point spectrum. Then there are numbers $q_0,\dots,q_{n-1}$ between $\norm{A^{-1}}^{-1}$ and $\norm A$ with $F_q(z)=0$. If $A_{ii}=1$ for all $i$, then $\sum_lq_l=n$.
\end{proposition}

\begin{proof}
Let $M_\omega(A)x=z^nx$, that is, $z^n(D+\omega L)x=((1-\omega)D-\omega L^*)x$. Put $x_j=z^jy_j$ and divide the $i$-th component by $\omega z^i$. The terms with $j>i$ carry the factor $z^{j-i}$, and those with $j<i$ carry $z^nz^{j-i}=z^{n+j-i}$. With $[j-i]\in\{1,\dots,n-1\}$ denoting the residue of $j-i$ modulo $n$, the equation becomes
\begin{equation}\label{eq:shift}
 \sum_{j\ne i}z^{[j-i]}A_{ij}y_j=\frac{1-\omega-z^n}\omega\,A_{ii}y_i\qquad(1\le i\le n).
\end{equation}
Take the inner product with $y_i$ and sum over $i$. With $C_m=\sum_i\ip{y_i}{A_{i,i+m}y_{i+m}}$ this gives
\[
 \sum_{m=1}^{n-1}C_mz^m=\frac{1-\omega-z^n}\omega\,C_0 .
\]
Now let $y^{(l)}=(e^{-\ii\theta_lj}y_j)_j$ and $q_l=\ip{y^{(l)}}{Ay^{(l)}}/\norm y^2$. Since $\norm{y^{(l)}}=\norm y$, the numbers $q_l$ lie in the stated interval, and
\[
 \ip{y^{(l)}}{Ay^{(l)}}=\sum_{i,j}e^{\ii\theta_l(i-j)}\ip{y_i}{A_{ij}y_j}=\sum_{m=0}^{n-1}e^{-\ii\theta_lm}C_m,\qquad\text{so}\qquad C_m=\norm y^2c_m .
\]
This is $F_q(z)=0$. If $A_{ii}=1$ for all $i$, then $c_0=C_0/\norm y^2=1$. If $z^n$ only belongs to the approximate point spectrum, apply the computation to unit vectors $x^{(\nu)}$ with $\norm{M_\omega(A)x^{(\nu)}-z^nx^{(\nu)}}\to0$. All equations hold up to terms that tend to $0$, the vectors $q^{(\nu)}$ stay in a compact set, and every limit point $q$ satisfies $F_q(z)=0$.
\end{proof}

Let
\[
 r(q)=\max\{\abs z:F_q(z)=0\}.
\]
This function is continuous on $(0,\infty)^n$, because $F_q$ has degree $n$ and leading coefficient $c_0/\omega>0$, and $r(tq)=r(q)$ for $t>0$.

\begin{corollary}\label{cor:reduce}
The supremum of $\rho(M_\omega(A))$ over all $A$ with $n$ blocks and $\kappa(A)\le\kappa$ equals $\max\{r(q)^n:q\in[1,\kappa]^n\}$. Over all $A$ with $A_{ii}=1$ and $\sigma\le A\le L$ it equals $\max\{r(q)^n:q\in[\sigma,L]^n,\ \sum_lq_l=n\}$.
\end{corollary}

\begin{proof}
A point of modulus $\rho(M_\omega(A))$ in the spectrum is a boundary point of the spectrum and belongs to the approximate point spectrum. After multiplication of $A$ by a constant the spectrum of $A$ lies in $[1,\kappa]$. So the upper bounds follow from Proposition~\ref{prop:average}, and Lemma~\ref{lem:circ} shows that they are attained.
\end{proof}

\section{Convex directions}\label{sec:convex}

An arc is a set of consecutive residues modulo $n$.

\begin{lemma}\label{lem:convex}
Let $q^0,q^1\in(0,\infty)^n$ with $\sum_lq^0_l=\sum_lq^1_l$. Suppose that the residues modulo $n$ are divided into two disjoint arcs $I_+$ and $I_-$ such that $q^1_l\ge q^0_l$ for $l\in I_+$ and $q^1_l\le q^0_l$ for $l\in I_-$. Then
\[
 r\bigl((1-s)q^0+sq^1\bigr)\le\max\bigl(r(q^0),r(q^1)\bigr)\qquad(0\le s\le1).
\]
\end{lemma}

\begin{proof}
Let $v=q^1-q^0\ne0$, $F_s=F_{(1-s)q^0+sq^1}$ and $G=F_1-F_0$. The coefficient $c_0$ is the same for $q^0$ and $q^1$, so
\[
 G(z)=\sum_{m=1}^{n-1}\hat v_mz^m,\qquad \hat v_m=\frac1n\sum_lv_le^{\ii\theta_lm},\qquad G(z)=\frac{1-z^n}n\sum_l\frac{v_l}{1-e^{\ii\theta_l}z}\quad(z^n\ne1).
\]

\emph{Step 1. $G$ has degree $n-1$, a simple zero at $0$, and $n-2$ zeros on the unit circle.} Let $V=\sum_{I_+}v_l=\sum_{I_-}\abs{v_l}>0$. For $z\ne0$ and $\abs z\ne1$ the points $p_l=1/(1-e^{\ii\theta_l}z)$ are distinct and lie in this cyclic order on a circle, the image of the circle of radius $\abs z$ under the map $v\mapsto1/(1-v)$. A line separates the points with $l\in I_+$ from those with $l\in I_-$. Hence
\[
 \sum_{l\in I_+}\frac{v_l}V\,p_l\ne\sum_{l\in I_-}\frac{\abs{v_l}}V\,p_l,
\]
which says $G(z)\ne0$. The same argument for the points $e^{\ii\theta_l}$ gives $\hat v_1\ne0$, and $\hat v_{n-1}=\overline{\hat v_1}$.

\emph{Step 2. the argument of $G$.} For $\abs\xi=1$ and $0<\abs z<1$ one has $\Ree\frac z{z-\xi}=\frac12-\frac{1-\abs z^2}{2\abs{z-\xi}^2}<\frac12$. By Step 1,
\begin{equation}\label{eq:growG}
 \Ree\frac{zG'(z)}{G(z)}\le1+\frac{n-2}2=\frac n2\qquad(0<\abs z<1).
\end{equation}

\emph{Step 3.} Suppose that $r((1-s)q^0+sq^1)>\max(r(q^0),r(q^1))$ for some $s$. By continuity there are a number $r<1$ with $r>\max(r(q^0),r(q^1))$, a parameter $s\in(0,1)$ and a point $z$ with $\abs z=r$ and $F_s(z)=0$. Since $F_s=F_0+sG=F_1-(1-s)G$,
\[
 F_0(z)=-s\,G(z),\qquad F_1(z)=(1-s)\,G(z),
\]
and $G(z)\ne0$ by Step 1. Therefore
\begin{equation}\label{eq:key}
 s\,\frac{zF_0'(z)}{F_0(z)}+(1-s)\frac{zF_1'(z)}{F_1(z)}=\frac{z\,(F_1'(z)-F_0'(z))}{G(z)}=\frac{zG'(z)}{G(z)} .
\end{equation}
All $n$ zeros $\zeta$ of $F_0$ and of $F_1$ satisfy $\abs\zeta<\abs z$, and then $\Ree\frac z{z-\zeta}>\frac12$. So the real part of the left side of \eqref{eq:key} is greater than $\frac n2$, which contradicts \eqref{eq:growG}.
\end{proof}

\begin{figure}[t]
\centering
\input{fig_edges}
\caption{The case $n=7$, $\kappa=5$, $\omega=1$. Left, the points $e^{\ii\theta_l}z$ for the extremal $z$, labelled by $l$. A circle through $0$ and $1$, the preimage of the line in \eqref{eq:support}, separates the modes with eigenvalue $\kappa$ (orange) from those with eigenvalue $1$ (blue). Right, the level curve $\kappa_7(z)=5$ near $z=1$. Every corner belongs to a set $S$ of consecutive modes with eigenvalue $\kappa$, and every arc to one eigenvalue that moves from $1$ to $\kappa$ while the others are fixed. By Lemma~\ref{lem:convex} the modulus on each arc is largest at an end.}\label{fig:edges}
\end{figure}

For polynomials on a segment, \eqref{eq:growG} is Rantzer's phase growth condition \cite{Rantzer} for the disc $\abs z<r$. The edge theorem \cite{BHL} reduces questions about zeros on a polytope of polynomials to its edges; Lemma~\ref{lem:convex} reduces them to vertices for the edges needed here.

\section{\texorpdfstring{Proofs of Theorems~\ref{thm:main}--\ref{thm:unit}}{Proofs of the first three theorems}}\label{sec:proofs}

\subsection{Prescribed condition number}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $r=\max\{r(q):q\in[1,\kappa]^n\}$ and choose $q\in[1,\kappa]^n$ and $z$ with $\abs z=r$ and $F_q(z)=0$. The maximum is positive because the constant term is nonzero for $\omega\ne1$ and a nonconstant one-mode perturbation gives a nonzero lower coefficient for $\omega=1$. Put $u_l=u_l(z)$. The points $u_0,\dots,u_{n-1}$ are distinct and lie in this cyclic order on a circle, because $v\mapsto\frac{1+v}{1-v}-g$ is a M\"obius transformation. By \eqref{eq:Fu}, $0$ belongs to the convex polygon
\begin{equation}\label{eq:zonotope}
 Z(z)=\Bigl\{\sum_{l=0}^{n-1}q_lu_l(z):\ q\in[1,\kappa]^n\Bigr\}.
\end{equation}

\emph{Separation.} If $0$ were an interior point of $Z(z)$, then $0\in Z(z')$ for all $z'$ near $z$, and some of these have $\abs{z'}>r$. So $0$ lies on the boundary of $Z(z)$, and there is a real $\vartheta$ with
\begin{equation}\label{eq:support}
 \Ree\Bigl(e^{-\ii\vartheta}\sum_lq'_lu_l\Bigr)\le0=\Ree\Bigl(e^{-\ii\vartheta}\sum_lq_lu_l\Bigr)\qquad(q'\in[1,\kappa]^n).
\end{equation}
Hence $q_l=\kappa$ if $\Ree(e^{-\ii\vartheta}u_l)>0$, and $q_l=1$ if $\Ree(e^{-\ii\vartheta}u_l)<0$. The line $\Ree(e^{-\ii\vartheta}u)=0$ meets the circle in at most two points. So at most two coordinates of $q$ are not determined. If there are two of them, $q_i$ and $q_j$, then $q_iu_i+q_ju_j$ is given and all these vectors are parallel to the line. This is one real linear equation for $(q_i,q_j)$, its solutions in the square $[1,\kappa]^2$ include a point of the boundary of the square, and we replace $(q_i,q_j)$ by this point. Now at most one coordinate of $q$, say $q_j$, differs from $1$ and $\kappa$.

\emph{Convex direction.} Let $q^0$ and $q^1$ arise from $q$ by setting $q_j=1$ and $q_j=\kappa$. After division by the sum of the coordinates, $q$ lies on the segment from $q^0$ to $q^1$. Its direction is positive in the coordinate $j$ and negative in all others, because $q^0/\sum q^0_l$ and $q^1/\sum q_l^1$ have the same sum. Lemma~\ref{lem:convex} with $I_+=\{j\}$ gives
\[
 r=r(q)\le\max(r(q^0),r(q^1))\le r .
\]
So the maximum is attained for some $q$ with $q_l=\kappa$ for $l\in S$ and $q_l=1$ for $l\notin S$. Here $S$ consists of the $l$ with $\Ree(e^{-\ii\vartheta}u_l)>0$ and possibly of one or two $l$ with $\Ree(e^{-\ii\vartheta}u_l)=0$. The points $u_l$ on one side of a line form an arc, and points on the line are adjacent to it. So $S$ is an arc.

\emph{The matrices $A_k$.} Let $k=\abs S$. If $k=0$ or $k=n$, then $F_q(z)$ is a multiple of $\frac1\omega z^n+1-\frac1\omega$ and $r^n=\abs{1-\omega}$. Since $\det M_\omega(A)=(1-\omega)^n$ for every $n\times n$ matrix $A$ with blocks of size one, $\rho(M_\omega(A_1))\ge\abs{1-\omega}$, and $k=1$ gives the maximum as well. Let $1\le k\le n-1$. Then $C_q=1+(\kappa-1)\Pi_S$, where $\Pi_S=(\frac1n\sum_{l\in S}e^{\ii\theta_l(j-i)})_{i,j}$. If $\alpha$ is the mean of the $k$ consecutive frequencies in $S$, then
\[
 \frac1n\sum_{l\in S}e^{\ii\theta_l(j-i)}=e^{\ii\alpha(j-i)}(P_k)_{ij}.
\]
Hence $C_q$ is the conjugate of $A_k$ by a diagonal unitary matrix, and the matrices $M_\omega(C_q)$ and $M_\omega(A_k)$ are similar. By Corollary~\ref{cor:reduce} and Lemma~\ref{lem:circ}, $A_k$ attains the maximum.

\emph{The equation \eqref{eq:Rn}.} Let $a_m=(A_k)_{i,i+m}$ for $0\le m\le n-1$. Since $a_{n-m}=(-1)^{k-1}a_m$ for $1\le m\le n-1$, the computation that led to \eqref{eq:shift}, with $x_j=z^j$ and the eigenvalue $(-1)^{k-1}z^n$, gives
\[
 \sum_{m=1}^{n-1}a_mz^m=\frac{1-\omega-(-1)^{k-1}z^n}\omega\,a_0 .
\]
Here $a_0=1+(\kappa-1)k/n$ and $a_m/a_0=\tau_k\sin(\pi km/n)/\sin(\pi m/n)$. This is the equation in \eqref{eq:Rn}. Its solutions are the zeros of $F_q$ multiplied by $e^{\ii\alpha}$.

\emph{The limit \eqref{eq:uniform}.} Let $\mu_m=\sup_A\norm{M_\omega(A)^m}_A$. We have $\mu_m\ge R_n(\kappa,\omega)^m$, since the norm of an operator is at least its spectral radius. For each $m$ choose $A^{(m)}$ in the class with $\norm{M_\omega(A^{(m)})^m}_{A^{(m)}}\ge\frac12\mu_m$, scaled so that its spectrum lies in $[1,\kappa]$. The orthogonal sum $A=\bigoplus_mA^{(m)}$ is a positive definite operator with $n$ blocks and spectrum in $[1,\kappa]$, and $M_\omega(A)=\bigoplus_mM_\omega(A^{(m)})$. Therefore $\mu_m\le2\norm{M_\omega(A)^m}_A$, and
\[
 \limsup_{m\to\infty}\mu_m^{1/m}\le\lim_{m\to\infty}\norm{M_\omega(A)^m}_A^{1/m}=\rho(M_\omega(A))\le R_n(\kappa,\omega).\qedhere
\]
\end{proof}

For $n=2$ and $\omega=1$, \eqref{eq:Rn} is $z^2+\tau_1z=0$ with $\tau_1=\frac{\kappa-1}{\kappa+1}$. For $n=3$ and $\omega=1$ it is $z^2+\tau_1(z+1)=0$ for $k=1$, where $\abs z^2=\tau_1=\frac{\kappa-1}{\kappa+2}$, and $z^2-\tau_2(1-z)=0$ for $k=2$, where $\tau_2=\frac{\kappa-1}{2\kappa+1}$ and the zero of largest modulus is
\[
 z=-\frac{\tau_2+\sqrt{\tau_2^2+4\tau_2}}2=-\frac2{\sqrt{1+4/\tau_2}-1},\qquad 1+\frac4{\tau_2}=9+\frac{12}{\kappa-1}.
\]
With $s=3/(\kappa-1)$ the moduli are $(1+s)^{-1/2}$ and $2(\sqrt{9+4s}-1)^{-1}$. The second is larger, because $9+4s<(1+2\sqrt{1+s})^2$. This proves \eqref{eq:R23}.

\subsection{All eigenvalues}

\begin{proof}[Proof of Theorem~\ref{thm:all}]
By Proposition~\ref{prop:average}, Lemma~\ref{lem:circ} and \eqref{eq:Fu}, $z^n$ is an eigenvalue for some $A$ with spectrum in $[1,\kappa]$ if and only if $0\in Z(z)$, with $Z(z)$ from \eqref{eq:zonotope}. Let $n\ge3$. A line through $0$ contains at most two of the $n$ distinct points $u_l$, so $Z(z)$ is a polygon with interior points, and each of its edges is parallel to some $u_j\ne0$. The normals of the edges are therefore among the vectors $\pm\ii u_j$. So $0\in Z(z)$ if and only if the support function of $Z(z)$ is nonnegative at all $\pm\ii u_j$. Since $\Ree(\overline{\ii u_j}\,u_l)=\Imm(u_l\overline{u_j})$, its values there are
\[
 \max_{q\in[1,\kappa]^n}\ \pm\sum_lq_l\Imm(u_l\overline{u_j})=\kappa N_j^\pm(z)-N_j^\mp(z).
\]
These are all nonnegative if and only if $\kappa_n(z)\le\kappa$.

Now let $\omega=1$, so that $u_l=2v_l/(1-v_l)$ with $v_l=e^{\ii\theta_l}z$. The number $\kappa_n(z)$ is finite if and only if $\sum_lq_lu_l=0$ for some $q\in(0,\infty)^n$. With $a_l=q_l/\abs{1-v_l}^2$ this equation reads
\[
 0=\sum_la_lv_l(1-\overline{v_l})=z\sum_la_l\bigl(e^{\ii\theta_l}-\bar z\bigr),
\]
and it has a positive solution $a$ if and only if $\bar z$, and hence $z$, is an interior point of $\cZ_n$. Finally $0$ is an eigenvalue of every $M_1(A)$.
\end{proof}

\subsection{Normalised diagonal}

\begin{proof}[Proof of Theorem~\ref{thm:unit}]
(a) Let $\cQ=\{q\in[\sigma,L]^n:\sum_lq_l=n\}$, and let $q\in\cQ$ and $z$ satisfy $F_q(z)=0$ with $\abs z=r=\max_\cQ r(\cdot)$. The maximum is again positive by a small sum-preserving perturbation of the constant vector. Put $u_l=u_l(z)$. For $n\ge3$ the points $u_l$ are not collinear, so the convex set $\{\sum_lq'_lu_l:q'\in\cQ\}$ has interior points. As before, $0$ is a boundary point of this set, and there is a real $\vartheta$ such that $q$ maximises $\sum_lq'_lt_l$ over $q'\in\cQ$, where $t_l=\Ree(e^{-\ii\vartheta}u_l)$. If $t_i>t_j$, then $q_i=L$ or $q_j=\sigma$, since otherwise a small amount could be moved from $q_j$ to $q_i$. So there is a threshold $t$ with $q_l=L$ for $t_l>t$ and $q_l=\sigma$ for $t_l<t$. The $l$ with $t_l>t$ form an arc $S$. At most two of the points $u_l$ lie on the line $\Ree(e^{-\ii\vartheta}u)=t$, and their indices are the neighbours of $S$, or neighbours of each other if $S$ is empty. If there are two such indices $i$ and $j$, then $q$ lies on the segment
\begin{equation}\label{eq:segment}
 \{q'\in\cQ:\ q'_l=L\ (l\in S),\ q'_l=\sigma\ (l\notin S\cup\{i,j\})\}.
\end{equation}
For $n=2$, $\cQ$ is such a segment with $S=\emptyset$.

The direction of the segment \eqref{eq:segment} is positive in one coordinate, negative in another and zero elsewhere, and the residues modulo $n$ can be divided into two arcs that separate $i$ from $j$. By Lemma~\ref{lem:convex} the maximum $r$ is attained at an end of the segment, where one of $q_i$, $q_j$ is equal to $\sigma$ or $L$. So in all cases $r$ is attained by some $q$ with the value $L$ on an arc, at most one value strictly between $\sigma$ and $L$, at a neighbour of this arc, and the value $\sigma$ elsewhere. The condition $\sum_lq_l=n$ determines the length $k$ of the arc and the intermediate value $\sigma+\varphi(L-\sigma)$. Rotation of the modes multiplies the zeros of $F_q$ by a number of modulus one, and reflection replaces them by their conjugates. Hence all these $q$ give the same $r(q)$. If $\varphi=0$, then $C_q=\sigma+(L-\sigma)\Pi_S$ with $L-\sigma=(1-\sigma)n/k$, and we conclude as in the proof of Theorem~\ref{thm:main}.

(b) Let $A_{ii}=1$ and $A\ge\sigma$. For a unit vector $x$ let $x^{(l)}=(e^{-\ii\theta_lj}x_j)_j$. Then $\sum_l\ip{x^{(l)}}{Ax^{(l)}}=n\sum_i\ip{x_i}{A_{ii}x_i}=n$, and all terms are at least $\sigma$, so $\ip x{Ax}\le n-(n-1)\sigma$. This is the largest $L$ in (a), for which $k=1$ and $\varphi=0$. Since $P_1=\frac1nJ$, the extremal matrix is $\sigma+(1-\sigma)J$. It does not change when the blocks are permuted, so the largest value over $A$ of the minimum over all orders is the same. For this matrix $c_0=1$ and $c_m=1-\sigma$ for $m\ne0$. If $\omega=1$, then
\[
 (z-1)F_q(z)=(z-1)\bigl(z^n+(1-\sigma)(z+\dots+z^{n-1})\bigr)=z\bigl(z^n-\sigma z^{n-1}-(1-\sigma)\bigr).\qedhere
\]
\end{proof}

\section{Sharp constants}\label{sec:constants}

\subsection{The eigenvalues near 1}

Write $z=e^{-W/n}$ with $\Ree W>0$, so that $\abs z^n=e^{-\Ree W}$. Then $\frac{1+e^{\ii\theta_l}z}{1-e^{\ii\theta_l}z}=\coth(\frac W{2n}-\frac{\pi\ii l}n)$, and $F_q(z)=0$ becomes
\begin{equation}\label{eq:W}
 \frac1n\sum_{l=0}^{n-1}q_l\coth\Bigl(\frac W{2n}-\frac{\pi\ii l}n\Bigr)=gc_0,\qquad \sum_{l=0}^{n-1}\coth\Bigl(\frac W{2n}-\frac{\pi\ii l}n\Bigr)=n\coth\frac W2 .
\end{equation}
The second formula is \eqref{eq:Fu} for constant $q$. Let $a=q_0$ and suppose $0<a\le q_l\le b$ for all $l$. Then \eqref{eq:W} is equivalent to
\begin{equation}\label{eq:B}
 \coth\frac W2=B(W),\qquad B(W)=\frac1a\Bigl(gc_0-\frac1n\sum_{l=1}^{n-1}(q_l-a)\coth\Bigl(\frac W{2n}-\frac{\pi\ii l}n\Bigr)\Bigr).
\end{equation}
Since $\coth(-\ii y)=\ii\cot y$,
\begin{equation}\label{eq:B0}
 B(0)=\frac{gc_0-\ii T}a,\qquad T=\frac1n\sum_{l=1}^{n-1}(q_l-a)\cot\frac{\pi l}n .
\end{equation}

\begin{lemma}\label{lem:root}
There is a constant $C$, depending only on $b/a$, such that if $\abs{B(0)}\ge C$, then \eqref{eq:B} has a solution with
\[
 W=\frac2{B(0)}+O(\abs{B(0)}^{-3}),\qquad \Ree W=\frac{2a\,gc_0}{g^2c_0^2+T^2}+O(\abs{B(0)}^{-3}),
\]
and the constants in $O$ depend only on $b/a$.
\end{lemma}

\begin{proof}
For $\abs W\le1$ and $m=\min(l,n-l)$ we have $\abs{\sinh(\frac W{2n}-\frac{\pi\ii l}n)}\ge\frac2\pi\cdot\frac{\pi m-1/2}n\ge\frac mn$, so
\[
 \abs{B'(W)}\le\frac{b-a}{2an^2}\sum_{l=1}^{n-1}\Bigl|\sinh\Bigl(\frac W{2n}-\frac{\pi\ii l}n\Bigr)\Bigr|^{-2}\le\frac{\pi^2(b-a)}{6a} .
\]
Since $2\arcoth B=2/B+O(\abs B^{-3})$, the map $W\mapsto2\arcoth B(W)$ is a contraction of the disc $\abs W\le4/\abs{B(0)}$ if $\abs{B(0)}$ is large, and its fixed point is $\frac2{B(W)}+O(\abs{B(0)}^{-3})=\frac2{B(0)}+O(\abs W\abs{B(0)}^{-2})+O(\abs{B(0)}^{-3})$.
\end{proof}

\begin{lemma}\label{lem:lower}
Fix $0<a_0<b$ and $g_0>0$. For all $n$, all $q\in[a_0,b]^n$, all $g\ge g_0$ and all solutions of \eqref{eq:W} with $\Ree W>0$,
\begin{equation}\label{eq:lower}
 \Ree W\ge(2a_0-o(1))\,\frac{gc_0}{g^2c_0^2+Y^2},\qquad Y=\frac{b-a_0}\pi(\log n+2),
\end{equation}
where $o(1)\to0$ as $n\to\infty$, uniformly in $q$, $g$ and $W$.
\end{lemma}

\begin{proof}
Rotating the modes, we may assume $\abs\Theta\le\pi$ for $W=X+\ii\Theta$. The right side of \eqref{eq:lower} is at most $a_0/Y$, which tends to $0$, so we may also assume $X\to0$. Write \eqref{eq:W} as
\begin{equation}\label{eq:split}
 a_0\coth\frac W2+\frac{q_0-a_0}n\coth\frac W{2n}=\beta,\qquad \beta=gc_0-\frac1n\sum_{l\ne0}(q_l-a_0)\coth\Bigl(\frac W{2n}-\frac{\pi\ii l}n\Bigr).
\end{equation}
Let $\varphi_l=\frac{\Theta-2\pi l}n$ with $\abs l\le\frac n2$, so that $\abs{\varphi_l}\ge(2\abs l-1)\frac\pi n$ for $l\ne0$. From
\[
 \coth\frac{\eta+\ii\varphi}2=\frac{\sinh\eta-\ii\sin\varphi}{\cosh\eta-\cos\varphi}
\]
we see that the terms with $l>0$ and those with $l<0$ contribute to $\Imm\beta$ with opposite signs, except for $O(1)$ terms with $\abs{\varphi_l}$ near $\pi$, which are $O(1/n)$. Since $\abs{\cot(\varphi/2)}\le2/\abs\varphi$,
\[
 \abs{\Imm\beta}\le\frac{b-a_0}n\sum_{1\le l\le(n+1)/2}\frac{2n}{(2l-1)\pi}+O\Bigl(\frac1n\Bigr)\le Y+O\Bigl(\frac1n\Bigr).
\]
The real parts of all terms in \eqref{eq:split} are positive, so $0<\Ree\beta\le gc_0$, and
\[
 gc_0-\Ree\beta\le\frac bn\sum_{l\ne0}\frac{\sinh(X/n)}{1-\cos\varphi_l}=O(X).
\]
Thus $\Ree\beta=gc_0-O(X)$ is bounded below. The left side of \eqref{eq:split} has the real part $a_0\frac{\sinh X}{\cosh X-\cos\Theta}+\frac{q_0-a_0}n\frac{\sinh(X/n)}{\cosh(X/n)-\cos(\Theta/n)}$. As $X\to0$ this stays bounded below only if $\Theta\to0$. So $W\to0$, both hyperbolic cotangents can be expanded at $0$, and \eqref{eq:split} becomes $\frac{2q_0}W+O(\abs W)=\beta$. Hence $\abs\beta\to\infty$, $W=\frac{2q_0}\beta(1+O(\abs\beta^{-2}))$ and
\[
 X=2q_0\,\frac{\Ree\beta+O(\abs\beta^{-1})}{\abs\beta^2}\ge(2a_0-o(1))\,\frac{gc_0}{g^2c_0^2+Y^2}.\qedhere
\]
\end{proof}

\subsection{\texorpdfstring{Proof of Theorem~\ref{thm:const}}{Proof of the theorem on constants}}

(a) Let $q$ be equal to $\kappa$ on an arc $S$ with $k$ elements, $1\le k\le n-1$, and to $1$ elsewhere, and let $\kappa\to\infty$ with $n$ and $g$ fixed. The polynomials $\frac1\kappa F_q$ converge to $F_{1_S}$, which by \eqref{eq:Fu} and the proof of Lemma~\ref{lem:circ} has in $\abs z\ge1$ only the zeros $e^{-\ii\theta_j}$ with $j\notin S$. They are simple, since $\Ree\sum_{l\in S}u_l=-gk\ne0$ there. So for large $\kappa$ the zeros of $F_q$ with $\abs z$ near $1$ are close to these $n-k$ points, one to each, and the others stay in a disc $\abs z\le1-\delta$. We rotate the modes by $j$. The zero near $e^{-\ii\theta_j}$ then corresponds to a solution of \eqref{eq:B} near $W=0$ for $a=1$ and an arc $\{p+1,\dots,p+k\}\subset\{1,\dots,n-1\}$, and
\[
 c_0=\frac{\kappa k}n+O(1),\qquad T=\frac{\kappa-1}n\,S_{k,p},\qquad S_{k,p}=\sum_{l=1}^k\cot\frac{\pi(l+p)}n .
\]
Lemma~\ref{lem:root}, whose proof applies here with $B(W)=B(0)+O(\kappa\abs W)$ and an error $O(\kappa^{-2})$, gives
\begin{equation}\label{eq:ReWk}
 \Ree W=\frac{2n}\kappa\cdot\frac{kg}{k^2g^2+S_{k,p}^2}+O(\kappa^{-2}).
\end{equation}
The cotangent decreases on $(0,\pi)$ and $\cot(\pi-x)=-\cot x$, so $S_{k,p}$ decreases from $S_k$ at $p=0$ to $-S_k$ at $p=n-1-k$. Hence $\abs{S_{k,p}}\le S_k$, and the smallest value of \eqref{eq:ReWk} is reached at $p=0$. By Theorem~\ref{thm:main},
\begin{equation}\label{eq:Rexp}
 R_n(\kappa,\omega)=1-\frac2\kappa\min_{1\le k\le n-1}\frac{nkg}{k^2g^2+S_k^2}+O(\kappa^{-2}).
\end{equation}
For $g=1$ this is the first part of \eqref{eq:an}.

For the limit let $H_k=1+\frac12+\dots+\frac1k$. From $\cot x<1/x$ on $(0,\pi)$ we get $S_k\le\frac n\pi H_k$ and
\begin{equation}\label{eq:Hk}
 n\cdot\frac{nk}{k^2+S_k^2}\ge\Bigl(\frac k{n^2}+\frac{H_k^2}{\pi^2k}\Bigr)^{-1}\ge\Bigl(\frac1n+\frac{H_k^2}{\pi^2k}\Bigr)^{-1}.
\end{equation}
The numbers $H_k^2/k$ are $1,\frac98,\frac{121}{108},\dots$, and they decrease from $k=2$ on. So the right side of \eqref{eq:Hk} is at least $\frac{8\pi^2}9-O(\frac1n)$, and for $k\ne2$ at least $\frac{108\pi^2}{121}-O(\frac1n)$. For $k=2$ we have $S_2=\frac{3n}{2\pi}+O(\frac1n)$, and the left side tends to $2\pi^2/(\frac32)^2=\frac{8\pi^2}9$. For every $n\ge3$ the value of $\frac{nk}{k^2+S_k^2}$ at $k=2$ is smaller than at $k=1$, because $S_1=\cot\frac\pi n$, $S_2=\cot\frac\pi n+\cot\frac{2\pi}n$ and
\[
 \frac{4+S_2^2}{1+S_1^2}=(4+S_2^2)\sin^2\frac\pi n=2+\frac1{4\cos^2(\pi/n)}>2 .
\]
So $A_1$ is not extremal for large $\kappa$.

(b) We prove $1-R_n(\kappa,\omega)=(2\pi^2g+o(1))/((\kappa-1)^2\log^2n)$ for every fixed $\omega$. In Lemma~\ref{lem:lower} take $a_0=1$ and $b=\kappa$. Since $1\le c_0\le\kappa$, the right side of \eqref{eq:lower} is at least $(2-o(1))g/(g^2\kappa^2+Y^2)$, which gives the lower bound for $1-R_n$. For the upper bound let $k=\lceil n/\log n\rceil$ and $q_l=\kappa$ for $1\le l\le k$, $q_l=1$ otherwise. Then $c_0\to1$, and since $\cot x=\frac1x+O(x)$,
\[
 T=\frac{\kappa-1}n\sum_{l=1}^k\cot\frac{\pi l}n=\frac{\kappa-1}\pi\bigl(\log k+O(1)\bigr)=\frac{\kappa-1+o(1)}\pi\log n .
\]
Lemma~\ref{lem:root} gives a solution with $\Ree W=(2g+o(1))/T^2$.

(c) Let $q_1=n-(n-1)\sigma$ and $q_l=\sigma$ for $l\ne1$, so that $c_0=1$. By \eqref{eq:W},
\begin{equation}\label{eq:equiW}
 \sigma\coth\frac W2=g-(1-\sigma)\coth\Bigl(\frac W{2n}-\frac{\pi\ii}n\Bigr).
\end{equation}
For fixed $n$ and $\sigma\to0$ we argue as in (a). The zeros with $\abs z$ near $1$ correspond to the modes with eigenvalue $\sigma$, and the one near $W=0$ is
\begin{equation}\label{eq:equiexp}
 W=\frac{2\sigma}{g-\ii\cot\frac\pi n}+O(\sigma^2),\qquad \Ree W=\frac{2\sigma g}{g^2+\cot^2\frac\pi n}+O(\sigma^2).
\end{equation}
For the other modes with eigenvalue $\sigma$, $\cot\frac\pi n$ is replaced by $\cot\frac{\pi(1+p)}n$ with $1\le p\le n-2$, whose modulus is not larger. With $g=1$ the first claim follows.

Now fix $\sigma$, let $g=1$ and $n\to\infty$. We place the large eigenvalue at $l=0$ and write $z=e^{-(\eta+\ii\psi)}$, $\abs\psi\le\pi$, $X=n\eta$, $\Theta=n\psi$, $v=\coth\frac{X+\ii\Theta}2$ and $c=\coth\frac{\eta+\ii\psi}2$. The equation is $\sigma v+(1-\sigma)c=1$, and we may assume $X\le1$. From $\Ree v=\frac12\tanh X\,(1+\abs v^2)$ we obtain
\begin{equation}\label{eq:tanh}
 \tanh X=\frac{2\sigma\,(1-(1-\sigma)\Ree c)}{\sigma^2+\abs{1-(1-\sigma)c}^2},\qquad \Imm c=\frac{-\sin\psi}{\cosh\eta-\cos\psi} .
\end{equation}
There is no solution with $\psi=0$, since $v,c>1$ there. By symmetry let $0<\psi\le\pi$. Since $\sigma\Imm v=-(1-\sigma)\Imm c\ge0$ and $\Imm v$ has the sign of $-\sin\Theta$, we have $\sin\Theta\le0$. So $\Theta$ lies in one of the intervals $[\pi,2\pi]$, $[3\pi,4\pi]$, \dots. In the first interval $\abs{\Imm c}$ is at least of order $n$, hence so is $\abs v$, and $\Theta=2\pi-O(\frac1n)$; such a solution exists by the argument of Lemma~\ref{lem:root} near $W=2\pi\ii$, where $\frac1\sigma\bigl(1-(1-\sigma)\coth\frac W{2n}\bigr)$ and its derivative are of order $n$. As $0<1-(1-\sigma)\Ree c\le1$, \eqref{eq:tanh} first gives $X=O(n^{-2})$, then $\Ree c=O(\frac1n)$, and then
\[
 X=\frac{(2+o(1))\sigma}{(1-\sigma)^2\cot^2(\pi/n)}=\frac{2\pi^2\sigma+o(1)}{(1-\sigma)^2n^2}.
\]
For solutions with $\Theta\ge3\pi$ and $X=O(n^{-2})$ we have $\Ree c=O(\frac1n)$ and $\abs{\Imm c}\le\cot\frac{3\pi}{2n}\le\frac{2n}{3\pi}$, so \eqref{eq:tanh} gives the larger value $X\ge(\frac{9\pi^2}2-o(1))\,\sigma/((1-\sigma)^2n^2)$.

(d) Take $a_0=\sigma$, $b=L$ and $c_0=1$. Lemma~\ref{lem:lower} gives $\Ree W\ge(2\pi^2\sigma g-o(1))/((L-\sigma)^2\log^2n)$. For the extremal $q$ of Theorem~\ref{thm:unit}(a) with the arc $\{1,\dots,k\}$ and the intermediate value at $k+1$ we have $k/n\to(1-\sigma)/(L-\sigma)\in(0,1)$, so $T=\frac{L-\sigma}\pi\log n+O(1)$, and Lemma~\ref{lem:root} gives equality.\hfill$\qed$

\subsection{\texorpdfstring{Proof of Theorem~\ref{thm:relax}}{Proof of the theorem on relaxation}}

(a) The right side of \eqref{eq:equiW} at $W=0$ is $g-\ii(1-\sigma)\cot\frac\pi n$. Its modulus is at least $(1-\sigma)\cot\frac\pi n>0$ for all $g>0$, so the expansion \eqref{eq:equiexp} of the solution near $W=0$ is uniform in $g>0$. Since $\frac{2g}{g^2+y^2}\le\frac1y$, for every $\omega$ the equicorrelation matrix has
\[
 \rho(M_\omega(A))\ge1-\sigma\tan\frac\pi n-O(\sigma^2).
\]
For $g=\cot\frac\pi n$, that is, $\omega=2/(1+\cot\frac\pi n)$, the maximum over $A$ is $1-\sigma\tan\frac\pi n+O(\sigma^2)$, by Theorem~\ref{thm:unit}(b) and \eqref{eq:equiexp}.

(b) For the matrix used in part (d) above, Lemma~\ref{lem:root} gives for every $g>0$ a solution with
\[
 \Ree W\le\frac{2\sigma g}{g^2+T^2}+O(T^{-3})\le\frac\sigma T+O(T^{-3}),\qquad T=\frac{L-\sigma}\pi\log n+O(1),
\]
uniformly in $g$. This is a lower bound for both quantities. For the choice $g=Y$, Lemma~\ref{lem:lower} with $c_0=1$ gives $\Ree W\ge(2\sigma-o(1))\frac Y{2Y^2}=\frac{\sigma-o(1)}Y$ for all $A$.

(c) Let $h_k(g)=nkg/(k^2g^2+S_k^2)$. We have $S_k>0$ for $k\le n-2$ and $S_{n-1}=0$. For $k\le n-2$, $\abs{B(0)}$ is at least a constant times $\kappa$ for all $g>0$, so \eqref{eq:ReWk} for $p=0$ is uniform in $g>0$; for $k=n-1$ it is uniform in $g\ge g_0$ for every $g_0>0$. Since $h_1(g)\to0$ as $g\to0$ and $h_k(g)\to0$ as $g\to\infty$, the maximum of $\min_kh_k$ is attained at some $g_*>0$, and
\[
 \min_\omega R_n(\kappa,\omega)=1-\frac2\kappa\max_{g>0}\min_kh_k(g)+O(\kappa^{-2})
\]
follows from \eqref{eq:Rexp} at $g_*$ and the uniform expansions for the lower bound.

For the limit write $g=\gamma\sqrt n$. Then $\sqrt n\,h_{n-1}(g)=\frac n{(n-1)\gamma}$, and $\sqrt n\,h_2(g)\to\frac{8\pi^2}9\gamma$ for bounded $\gamma$. Hence $\limsup\sqrt n\,b_n\le\max_\gamma\min\bigl(\frac1\gamma,\frac{8\pi^2}9\gamma\bigr)=\frac{2\sqrt2\,\pi}3$, attained at $\gamma_*=\frac3{2\sqrt2\,\pi}$. For $\gamma=\gamma_*$ and all $k$, $S_k\le\frac n\pi H_k$ gives
\[
 \sqrt n\,h_k(g)\ge\Bigl(\frac{k\gamma_*}n+\frac{H_k^2}{\pi^2k\gamma_*}\Bigr)^{-1}.
\]
The first term in the bracket is at most $\gamma_*$ and tends to $0$ for bounded $k$. The second is at most $\frac9{8\pi^2\gamma_*}=\gamma_*$ and tends to $0$ as $k\to\infty$. So the bracket is at most $\gamma_*+o(1)$ for all $k$.\hfill$\qed$

\section{Three problems of Sun and Ye}\label{sec:SY}

\subsection{One sweep}

\begin{proof}[Proof of Theorem~\ref{thm:SY}(a)]
Let $\norm x_A=1$ and $v=x-M_1(A)x$. Since $M_1(A)=1-(D+L)^{-1}A$, we have $(D+L)v=Ax$ and
\begin{equation}\label{eq:energy}
 1-\norm{M_1(A)x}_A^2=2\Ree\ip v{Ax}-\ip v{Av}=2\Ree\ip v{(D+L)v}-\ip v{Av}=\ip v{Dv}.
\end{equation}
Write $A^{1/2}x=\sum_iV_ix_i$ with $V_i=A^{1/2}|_{H_i}$, so that $A_{ij}=V_i^*V_j$, and put
\[
 y_j=\sum_{i\ge j}V_ix_i,\qquad r_j=V_jv_j,\qquad \sum_j\norm{r_j}^2=\ip v{Dv}.
\]
The norm of $y_j$ is at most $\norm A^{1/2}\norm x\le\kappa(A)^{1/2}$. Therefore
\begin{equation}\label{eq:tails}
 1=\ip x{Ax}=\ip x{(D+L)v}=\sum_{i\ge j}\ip{V_ix_i}{V_jv_j}=\sum_{j=1}^n\ip{y_j}{r_j}\le\kappa(A)^{1/2}n^{1/2}\ip v{Dv}^{1/2},
\end{equation}
which is \eqref{eq:onesweep}.

\emph{The constant $4$, upper bound.} For every unit vector $e$ we have
\[
 \abs{\ip e{y_j}}+\abs{\ip e{y_1-y_j}}\le\sum_i\abs{\ip{V_i^*e}{x_i}}\le\norm x\Bigl(\sum_i\norm{V_i^*e}^2\Bigr)^{1/2}=\norm x\norm{A^{1/2}e}\le\kappa(A)^{1/2},
\]
so $\norm{2y_j-y_1}\le\kappa(A)^{1/2}$. Let $t=\ip v{Dv}$ and $w=A^{1/2}M_1(A)x$. Then $\norm{y_1}=1$, $\sum_jr_j=y_1-w$ and $\norm w^2=1-t$. The first row of $(D+L)v=Ax$ gives $V_1^*(y_1-r_1)=0$, hence $\ip{y_1}{r_1}=\norm{r_1}^2$. From \eqref{eq:tails},
\[
 2=2\norm{r_1}^2+\Ree\sum_{j\ge2}\ip{2y_j-y_1}{r_j}+\Ree\ip{y_1}{y_1-w-r_1}\le1+\norm{r_1}^2-\Ree\ip{y_1}w+\sqrt{\kappa(A)(n-1)t}.
\]
Moreover $2\Ree\ip{y_1}w=\norm{y_1}^2+\norm w^2-\norm{y_1-w}^2\ge2-t-nt$. Taking real parts, we obtain
\[
 2-\tfrac{n+3}2\,t\le\sqrt{\kappa(A)(n-1)t}.
\]
For $\kappa(A)\le\kappa$ replace $\kappa(A)$ on the right by $\kappa$. If $t\le4/((n-1)\kappa)$, the left side is $2-O(1/\kappa)$, so $t\ge(4-O(1/\kappa))/((n-1)\kappa)$.

\emph{The constant $4$, example.} Let $\epsilon=\kappa^{-1/4}$ and $A=1+(\kappa-1)cc^*$, where $c\in\R^n$ is the unit vector with $c_1=c_n$ and $c_2=\dots=c_{n-1}=\epsilon$. Choose $v$ with $v_1=0$ and $c_jv_j=1$ for $j\ge2$, and let $x=A^{-1}y$ with $y=(D+L)v$. Then
\[
 \ip v{Dv}=\sum_{j\ge2}\bigl(v_j^2+\kappa-1\bigr)=(n-1)\kappa+O(\kappa^{1/2}),\qquad y_i=v_i+(\kappa-1)c_i(i-1).
\]
Since $A^{-1}\ge1-cc^*$, $\norm x_A^2=\ip y{A^{-1}y}$ is at least the squared distance of $y$ from the line $\R c$. The components $y_2,\dots,y_{n-1}$ are $O(\kappa^{3/4})$, $y_1=0$, $y_n=(n-1)\kappa c_n+O(\kappa^{1/2})$ and $c_1^2,c_n^2\to\frac12$, so this squared distance is $(\frac14+o(1))(n-1)^2\kappa^2$. By \eqref{eq:energy}, $1-\norm{M_1(A)}_A^2\le\ip v{Dv}/\norm x_A^2=(4+o(1))/((n-1)\kappa)$.
\end{proof}

\begin{remark}
Let $A$ be positive semidefinite with invertible $D$. The error $x$ then matters only modulo the kernel of $A$, and the proof of \eqref{eq:onesweep} applies to the representative $x$ orthogonal to the kernel. So \eqref{eq:onesweep} holds if $\kappa(A)$ is defined with the smallest nonzero eigenvalue of $A$. For the method of Kaczmarz this covers consistent systems $Bx=b$ with dependent rows of arbitrary norms, and $\kappa(A)$ is the square of the ratio of the extreme nonzero singular values of $B$.
\end{remark}

\subsection{Scaling of the diagonal}

\begin{proof}[Proof of Theorem~\ref{thm:SY}(b)]
By the Cauchy--Schwarz inequality $A\le nD$, so $\norm{\widehat A}\le n$. Moreover $\ip x{Ax}\ge\lambda_{\min}(A)\norm x^2\ge\kappa(A)^{-1}\ip x{Dx}$, since $D\le\norm A$. This gives $\kappa(\widehat A)\le n\kappa(A)$.

For the lower bound let $A=\epsilon+vv^*$ with $v\in\R^n$, $v_i>0$, $v_1^2=\frac12$ and $v_i^2=\frac1{2(n-1)}$ for $i\ge2$. Then $\kappa(A)=(1+\epsilon)/\epsilon$ and $D_{ii}=\epsilon+v_i^2$. The extreme eigenvalues of $\widehat A$ are the extreme values of $\ip x{Ax}/\ip x{Dx}$. For $x_i=1/v_i$ this quotient is at least $n^2/(n+O(\epsilon))$. For $x=(1,-(n-1)^{-1/2},\dots,-(n-1)^{-1/2})$ we have $\ip vx=0$, $\norm x^2=2$ and $\sum_iv_i^2x_i^2=\frac12+\frac1{2(n-1)}=\frac n{2(n-1)}$, so the quotient is at most $4\epsilon(n-1)/n$. Hence
\[
 \frac{\kappa(\widehat A)}{\kappa(A)}\ge\bigl(n-O(\epsilon)\bigr)\cdot\frac n{4\epsilon(n-1)}\cdot\frac\epsilon{1+\epsilon}\longrightarrow\frac{n^2}{4(n-1)}\qquad(\epsilon\to0).\qedhere
\]
\end{proof}

The asymptotic here concerns the scalar diagonal. The bound $n\kappa(A)$ goes back to van der Sluis \cite{Sluis}, who compared $\widehat A$ with all other diagonal scalings.

Jambulapati, Li, Musco and Sidford~\cite[Proposition~3]{JLMS} already showed that the ratio to the optimally scaled condition number is unbounded, using two blocks with opposite effects on the extreme eigenvalues. This answers the constant-bound part of Question 2, since one can start with the optimally scaled matrix. We vary the block sizes to approach the dimension bound and determine its second term.

\begin{proof}[Proof of the asymptotic in Theorem~\ref{thm:SY}(b)]
Let $J_j$ denote the all-ones matrix of size $j$. For $2\le r<n$ use
\[
 A=\epsilon I+\frac{J_{n-r}}{n-r}\oplus\left(I_r-\frac{J_r}{r}\right),
\]
where the scalar shift acts on the whole direct sum. As $\epsilon\downarrow0$, the first normalized block has largest eigenvalue tending to $n-r$. The second has smallest eigenvalue $\epsilon/(\epsilon+1-1/r)$. Since $\kappa(A)=(1+\epsilon)/\epsilon$, the limiting ratio is at least $(n-r)(1-1/r)$. Take $r$ nearest to $\sqrt n$.

For the upper bound normalize $\|A\|=1$ and write $q$ and $\beta$ for the extreme eigenvalues of $\widehat A$, $u=n-q$, $T=\operatorname{tr} A$. Then $\beta\le u/(n-1)$ by the trace. Also $T\le1+u$. Indeed separate the top rank-one summand of $\widehat A$ before conjugation by $D^{1/2}$. Its conjugate is dominated by $A\le I$ and has trace at most one. The remainder has trace at most $u$ since $D\le I$.

For $\beta<1$ take a Euclidean unit vector $x$ with $Ax=\beta Dx$ and set $d=\ip x{Dx}$. The ratio is at most $qd$, since $\lambda_{\min}(A)\le\beta d$. Cauchy--Schwarz for $I-A$ gives
\[
 (1-\beta D_{ii})^2|x_i|^2\le (1-D_{ii})(1-\beta d).
\]
Coordinates with $D_{ii}=1$ have $x_i=0$. Jensen's inequality for $z/(1-z)$ therefore gives
\[
 \frac d{1-d}\le\sum_{D_{ii}<1}|x_i|^2\frac{D_{ii}}{1-D_{ii}}\le\frac{T}{(1-\beta)^2}.
\]
Consequently
\[
 qd\le n-u-\frac{q(1-\beta)^2}{u+2}\le n-u-\frac n{u+2}+5
 \le n-2\sqrt n+7 .
\]
Here $(n-q+2q\beta)/(u+2)\le 1+2n/(n-1)\le5$. If $\beta=1$ the normalized matrix is the identity.
\end{proof}

\subsection{Triangular truncation}

\begin{lemma}\label{lem:trunc}
Let $X=(X_{ij})_{1\le i,j\le m}$ be a block matrix. Its strictly lower block triangular part has norm at most $\bigl(1+\frac2\pi+\frac1\pi\log m\bigr)\norm X$.
\end{lemma}

\begin{proof}
Let $f$ be the function on $\Z/2m\Z$ with $f(d)=1$ for $1\le d\le m-1$, $f(0)=f(m)=\frac12$ and $f(d)=0$ for $m+1\le d\le2m-1$. Then $f(d)=\sum_s\mu_se^{\pi\ii sd/m}$ with $\mu_0=\frac12$ and
\[
 \mu_s=\frac1{2m}\sum_df(d)e^{-\pi\ii sd/m}=-\frac{\ii}{2m}\sum_{d=1}^{m-1}\sin\frac{\pi sd}m=\begin{cases}-\frac{\ii}{2m}\cot\frac{\pi s}{2m}&(s\text{ odd}),\\[2pt]0&(s\ne0\text{ even}).\end{cases}
\]
The matrix $(f(i-j)X_{ij})$ is $\sum_s\mu_sE^sXE^{-s}$ with $E=\operatorname{diag}(e^{\pi\ii j/m})_j$, so its norm is at most
\[
 \norm X\sum_s\abs{\mu_s}\le\Bigl(\frac12+\frac1m\sum_{\substack{0<s<m\\s\text{ odd}}}\frac{2m}{\pi s}\Bigr)\norm X\le\Bigl(\frac12+\frac2\pi\bigl(1+\tfrac12\log m\bigr)\Bigr)\norm X .
\]
Subtracting half of the block diagonal, which has norm at most $\frac12\norm X$, gives the strictly lower part.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:SY}(c)]
\emph{Upper bound.} Let $\tau=\norm A$. Since $A$ has unit diagonal, $1\le\tau\le n$ and $\abs{A_{ij}}\le1$. Divide $\{1,\dots,n\}$ into $m\le\frac n{\lfloor\tau\rfloor}+1\le\frac{3n}\tau$ intervals with at most $\tau$ elements. The part of $\Gamma(A)$ inside the diagonal blocks has norm at most $\tau$, since the Hilbert--Schmidt norm of the triangular part of a block of size $p\le\tau$ is at most $(p(p+1)/2)^{1/2}\le p$. The rest of $\Gamma(A)$ is the strictly lower block triangular part of $A$, and also of $A-\frac\tau2$, whose norm is at most $\frac\tau2$. By Lemma~\ref{lem:trunc},
\[
 \norm{\Gamma(A)}\le\tau+\frac\tau2\Bigl(1+\frac2\pi+\frac1\pi\log\frac{3n}\tau\Bigr)\le\tau\Bigl(2+\frac1{2\pi}\log\frac n\tau\Bigr),
\]
because $1+\frac12+\frac1\pi+\frac{\log3}{2\pi}<1.994$.

\emph{Lower bound.} Let $k$ be even and $K=2P_{k/2}$ for size $k$. This is a real positive semidefinite $k\times k$ matrix with unit diagonal and norm $2$. Its entries are $0$ for even $d=\abs{j-l}>0$ and $2(-1)^{(d-1)/2}/(k\sin(\pi d/k))$ for odd $d$. Let $\Gamma_0$ denote the strictly lower triangular part and let $x_j=k^{-1/2}\ii^j$. Since $\ii^{-d}(-1)^{(d-1)/2}=-\ii$ for odd $d$,
\[
 \ip x{\Gamma_0(K)x}=-\frac{2\ii}{k^2}\sum_{\substack{0<d<k\\d\text{ odd}}}\frac{k-d}{\sin(\pi d/k)}=-\frac{\ii}k\sum_{\substack{0<d<k\\d\text{ odd}}}\frac1{\sin(\pi d/k)},
\]
where the last step uses the symmetry $d\leftrightarrow k-d$. Since $\sin(\pi d/k)\le\pi\min(d,k-d)/k$, and since the sum of $\frac1d$ over the odd $d$ with $0<d<p$ is at least $\frac12\log p$ for every integer $p\ge1$, this gives $\norm{\Gamma_0(K)}\ge\frac1\pi\log\frac k2$.

Now let $A=K\otimes J_b$, where $J_b$ is the $b\times b$ matrix with all entries $1$, and let the $b$ indices of each block be consecutive. Then $A$ has unit diagonal and $\norm A=2b=2n/k$. Compress $\Gamma(A)$ to the vectors $x\otimes b^{-1/2}(1,\dots,1)$, $x\in\C^k$. The compression is $b\,\Gamma_0(K)+\frac{b+1}2$, and therefore
\[
 \norm{\Gamma(A)}\ge b\,\norm{\Gamma_0(K)}-\frac{b+1}2\ge\norm A\Bigl(\frac1{2\pi}\log\frac k2-\frac12\Bigr),\qquad \frac k2=\frac n{\norm A}.\qedhere
\]
\end{proof}

To deduce \eqref{eq:interp}, note that \eqref{eq:energy} and $x=A^{-1}\Gamma(A)v$ give $1-\norm{M_1(A)}_A^2\ge\lambda_{\min}(A)/\norm{\Gamma(A)}^2$ for a normalised diagonal, and $\lambda_{\min}(A)=\tau/\kappa(A)$. For bounded $\norm A$ the constant $\frac1{2\pi}$ agrees with Theorem~\ref{thm:const}(d): the resulting bound for $\norm{M_1(A)}_A^2$ is $1-(4\pi^2\sigma+o(1))/(L^2\log^2n)$, while the square of the spectral radius can be $1-(4\pi^2\sigma+o(1))/((L-\sigma)^2\log^2n)$.

\section{Cyclic projections}\label{sec:proj}

The common-phase argument and the selection of consecutive Fourier modes also occur in the proof of the spectral bounds for positive operators in~\cite[Sections on cyclic products and on matrices of given size]{Pos}. There the constraint is an upper bound for the trace. For projections we need the prescribed trace $n$, including the case when the optimal sum uses modes with negative cosine.
\begin{lemma}\label{lem:cyc}
Let $v_1,\dots,v_n$ be unit vectors in a Hilbert space with $\sum_jv_jv_j^*\le t$, and let $v_0=v_n$. Write $n=kt+s$ with an integer $k$ and $0\le s<t$. Then
\[
 \prod_{j=1}^n\abs{\ip{v_{j-1}}{v_j}}\le\Bigl(\frac1n\Bigl|t\sum_{l=0}^{k-1}e^{\ii\theta_l}+s\,e^{\ii\theta_k}\Bigr|\Bigr)^n .
\]
\end{lemma}

\begin{proof}
We may assume that no factor vanishes. Multiplying the vectors by numbers of modulus one, we may also assume that all the numbers $\ip{v_{j-1}}{v_j}$, $1\le j\le n$, have the same argument. The arithmetic--geometric mean inequality gives
\[
 \prod_j\abs{\ip{v_{j-1}}{v_j}}^{1/n}\le\frac1n\Bigl|\sum_j\ip{v_{j-1}}{v_j}\Bigr| .
\]
The Gram matrix $K=(\ip{v_i}{v_j})$ satisfies $0\le K\le t$ and has trace $n$. Let $f_l=n^{-1/2}(e^{\ii\theta_lj})_j$ and $\gamma_l=\ip{f_l}{Kf_l}$. Then $0\le\gamma_l\le t$, $\sum_l\gamma_l=n$, and $\sum_j\ip{v_{j-1}}{v_j}=\sum_l\gamma_le^{-\ii\theta_l}$. For given $\varphi$ the maximum of $\Ree e^{\ii\varphi}\sum_l\gamma_le^{-\ii\theta_l}=\sum_l\gamma_l\cos(\varphi-\theta_l)$ is attained when $\gamma_l=t$ on the $k$ modes with the largest cosines and $\gamma_l=s$ on the next one. These $k+1$ modes are consecutive with the last one at an end. All such $\gamma$ give the same modulus.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:proj}]
Let $B_j=\Pi_j-\Pi$, the orthogonal projection onto $V_j\cap V^\perp$. Then $\Pi_n\cdots\Pi_1-\Pi=B_n\cdots B_1=:T$, $(\Pi_n\cdots\Pi_1)^m-\Pi=T^m$, and $\norm{\sum_jB_j}=t$ by \eqref{eq:friedrichs}. Let $R=r_n(c)^n\le1$. We claim that for $\abs\lambda>R$
\begin{equation}\label{eq:resolvent}
 \norm{(T-\lambda)x}\ge\frac{\abs\lambda(\abs\lambda-R)}{1+\abs\lambda-R}\,\norm x .
\end{equation}
Let $\norm x=1$, $h=(T-\lambda)x$, $x_0=x$ and $x_j=B_jx_{j-1}$, so that $x_n=\lambda x+h$. If $x_n=0$, then $\norm h=\abs\lambda$. Otherwise put $v_j=x_j/\norm{x_j}$ for $1\le j\le n$ and $v_0=v_n$. Since $\ip{x_{j-1}}{x_j}=\norm{x_j}^2$,
\[
 \prod_{j=2}^n\ip{v_{j-1}}{v_j}=\prod_{j=2}^n\frac{\norm{x_j}}{\norm{x_{j-1}}}=\frac{\norm{x_n}}{\norm{x_1}},\qquad \abs{\ip{v_n}{v_1}}=\frac{\abs{\ip{\lambda x+h}{x_1}}}{\norm{x_n}\norm{x_1}}\ge\frac{\abs\lambda\norm{x_1}-\norm h}{\norm{x_n}} .
\]
As $v_j\in V_j\cap V^\perp$, we have $\sum_jv_jv_j^*\le\sum_jB_j\le t$. By Lemma~\ref{lem:cyc} the product of these $n$ numbers has modulus at most $R$, so $\norm h\ge(\abs\lambda-R)\norm{x_1}$. Together with $\norm{x_1}\ge\norm{x_n}\ge\abs\lambda-\norm h$ this gives \eqref{eq:resolvent}.

By \eqref{eq:resolvent} no $\lambda$ with $\abs\lambda>R$ belongs to the approximate point spectrum, hence none is a boundary point of the spectrum, and $\rho(T)\le R$. If $R>0$, integrate over the circle $\abs\lambda=R(1+\frac1m)$:
\begin{align*}
 \norm{T^m}=\Bigl\|\frac1{2\pi\ii}\oint\lambda^m(\lambda-T)^{-1}d\lambda\Bigr\|&\le\abs\lambda^{m+1}\,\frac{1+\abs\lambda-R}{\abs\lambda(\abs\lambda-R)}\\
 &=R^m\Bigl(1+\frac1m\Bigr)^m\Bigl(\frac mR+1\Bigr)\le e(m+1)R^{m-1}.
\end{align*}
If $R=0$, let the radius tend to $0$.

\emph{Equality.} Let $0\le c<1$, $\gamma_l=t$ for $0\le l\le k-1$ and $\gamma_k=s$. Let $V_j=\C v_j$ with $v_j=((\gamma_l/n)^{1/2}e^{\ii\theta_lj})_{0\le l\le k}$. These are unit vectors, and $\sum_jv_jv_j^*$ is the diagonal matrix with entries $\gamma_l$. Since $t<n$, at least two of the $\gamma_l$ are positive, the lines are not all equal, $V=0$, and the Friedrichs number is $c$ by \eqref{eq:friedrichs}. The number $\ip{v_j}{v_{j-1}}=\frac1n\sum_l\gamma_le^{-\ii\theta_l}$ does not depend on $j$ and has modulus $r_n(c)$, and
\[
 \Pi_n\cdots\Pi_1v_0=\prod_{j=1}^n\ip{v_j}{v_{j-1}}\,v_n,\qquad v_n=v_0 .
\]

If $c\ge\frac{n-2}{2(n-1)}$, then $t\ge\frac n2$ and $r_n(c)=\abs{(1-\beta)+\beta e^{2\pi\ii/n}}$ with $\beta=1-\frac tn$.
\end{proof}

In a real Hilbert space the bounds hold by complexification, and the lines $\C v_j$ in $\C^{k+1}=\R^{2k+2}$ become planes for which equality holds. For $n=3$ and $0<c\le\frac14$ we have $k=2$, $t=1+2c$ and $r_3(c)=\frac13\abs{t(1+e^{2\pi\ii/3})+(3-2t)e^{4\pi\ii/3}}=\frac13\abs{3-3t}=2c$.

If the subspaces are the orthogonal complements of the rows of a matrix $B$ with unit rows, then $\sum_j\Pi_j-n\Pi$ is $n-B^*B$ on $V^\perp$. So Theorem~\ref{thm:proj} bounds the factor per sweep of the method of Kaczmarz for consistent systems by
\[
 \Bigl(1-\frac{4\sigma}n\Bigl(1-\frac\sigma n\Bigr)\sin^2\frac\pi n\Bigr)^{n/2},
\]
when the smallest nonzero eigenvalue $\sigma$ of $BB^*$ satisfies $\sigma\le\frac n2$. In the remaining rank-one case all rows are parallel, so one projection suffices. If the rows are linearly independent, the smaller number in Theorem~\ref{thm:unit}(b) is the best bound. Both are $1-2\sigma\sin^2\frac\pi n+O(\sigma^2)$ as $\sigma\to0$.

\section{The best order}\label{sec:order}

The factor $R_n(\kappa)$ refers to a fixed order of the blocks. For an $n\times n$ matrix $A$ and a permutation $\pi$ let $A^\pi$ be the matrix with rows and columns permuted by $\pi$. How much can a good order help? For $A_1$ and $A_{n-1}$ it does not help at all: $(P_{n-1})_{ij}=\delta_{ij}-(-1)^{i-j}/n$, so $A_{n-1}$ is invariant under all permutations up to signs of the basis vectors. Therefore
\begin{equation}\label{eq:order}
 \max_{\kappa(A)\le\kappa}\ \min_\pi\ \rho(M_1(A^\pi))\ge\max\bigl(\rho(M_1(A_1)),\,\rho(M_1(A_{n-1}))\bigr).
\end{equation}
For $3\le n\le6$ one finds $a_n=\frac n{n-1}$ in Theorem~\ref{thm:const}(a), attained at $k=n-1$ only. So for these $n$ and large $\kappa$ there is equality in \eqref{eq:order}, and a good order does not improve the worst case. For large $n$ and $\kappa\to\infty$ the left side of \eqref{eq:order} lies between $1-2\pi^2/(n\kappa)$ and $1-16\pi^2/(9n\kappa)$ to leading order, so a good order saves at most one ninth of the sweeps in the worst case. For fixed $\kappa$ and $n\to\infty$, Oswald and Zhou \cite[Theorem 4]{OswaldZhou} proved that a suitable order removes the logarithm in Theorem~\ref{thm:const}(b). Their proof uses the paving theorem of Marcus, Spielman and Srivastava \cite{MSS}.

Numerical optimisation over real matrices $A$ and all orders for $5\le n\le9$ and several $\kappa$ between $1.3$ and $1000$ did not produce a matrix for which $\min_\pi\rho(M_1(A^\pi))$ exceeds the right side of \eqref{eq:order}. For fixed $\kappa>1$, as $n\to\infty$ the right side tends to the largest value of $e^{-\Ree W}$ over the solutions with $\Ree W>0$ of the two equations
\[
 e^W=1-\frac W{\kappa-1},\qquad e^W=1+\frac{\kappa W}{\kappa-1} .
\]
Indeed, place the exceptional mode at zero in \eqref{eq:W}. Before the limit the equations have $n(e^{W/n}-1)$ in place of $W$, and $W=0$ is extraneous. For the large exceptional mode expand $\coth(W/2)-1$ and $\coth(W/(2n))-1$ as reciprocals of exponentials minus one. The small exceptional mode gives the second equation by the same substitution. In $|\Imm W|\le n\pi$ bounded real parts force bounded imaginary parts by $|e^{W/n}-1|=O(1/n)$. Each limiting equation has zero as a simple root and no other root on the imaginary axis. Nonzero roots have positive real part. For the minus sign this follows by taking moduli, and for the plus sign use $(e^W-1)/W=\int_0^1 e^{sW}\,ds$. Nonzero roots exist, for example by the branches of the Lambert $W$ function. Local uniform convergence and the argument principle now give convergence of the least positive real parts.
Equality in \eqref{eq:order} would therefore give, for every $\kappa$, the best constant in the theorem of Oswald and Zhou. The averaging of Section~\ref{sec:average} uses a single order and says nothing about the other orders of the same matrix.

\begin{question}
Is there equality in \eqref{eq:order} for all $n$ and $\kappa$?
\end{question}
\section*{Acknowledgment}
AI assistance contributed to the mathematical analysis, drafting and revision of this paper.

\end{document}